\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Rational Probabilities and the Communication Cost of Private Sampling},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf 1}

\title{\bfseries\fontsize{17}{20}\selectfont Rational Probabilities and the Communication\\ Cost of Private Sampling}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Alice and Bob have private inputs and want to sample the same
output from a rational probability table. They use independent
private randomness and require perfect privacy. For arbitrary real
transition probabilities it is decidable whether a given bit budget
suffices. What changes if the probability of each bit, conditioned
on the sender's input and the transcript, must be rational?

We reduce nonnegative rank to the exact minimum worst-case
communication, with no limit on interaction. One positive rational
table requires 13 bits over the reals and 14 over the rationals.
For rational transitions the budget problem is computably
equivalent to the existence of a rational zero of an integer
polynomial. Recent results on Hilbert's tenth problem over the
rationals imply completeness for the computably enumerable sets
even at some fixed input and output sizes and budget $B$. The
reduction guarantees that the real optimum is $B$ and the rational
optimum is $B$ or $B+1$. For real transitions the
problem is complete for the existential theory of the reals already
in a logarithmic budget range.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
Guy Zyskind proposed looking for applications of recent mathematical
advances to secure computation. He asked for a theoretical boundary
or an improvement over existing constructions and for a comparison
with his earlier undecidability results. He selected the question
about rational probabilities for a separate paper with formal proofs.

OpenAI's Codex proposed using nonnegative rank and identified a
limitation of an initial construction with three messages. Codex
developed the two-sign construction and the stopping argument that
remove the message restriction, connected the reduction to rational
polynomial solvability, and wrote the manuscript. Codex agents
formalized the communication bounds and algebraic reductions in Lean.
Other Codex agents checked the proof and its use of prior work.
\clearpage
\pagenumbering{arabic}

\section{Introduction}

Alice and Bob receive private inputs and must agree on a sample
from a prescribed distribution. Each party should learn only what
its own input and the sample reveal. Suppose all entries in the
table of distributions are rational. Can irrational probabilities
in the protocol save communication?

Basu, Khorasgani, Maji and Nguyen~\cite{BKMN22} decide whether a
prescribed communication bound suffices for perfect privacy. Their
model allows arbitrary real biases. We compare two classes of
protocols. In one, every next-bit probability, conditional on the
sender's input and public transcript, belongs to $\Q$. In the
other, these probabilities may belong to $\R$. Write $C_K(T)$ for
the minimum worst-case number of bits in the class specified by
$K$, with value $+\infty$ if no finite protocol exists. We allow
either speaker to start and impose no further bound on the number
of messages.

\begin{theorem}\label{thm:gap}
There is a strictly positive rational table $T$ on $12$ Alice
inputs and $258$ Bob inputs for which
\[
                      C_{\R}(T)=13,\qquad C_{\Q}(T)=14 .
\]
Both costs are attained with at most four messages.
\end{theorem}

The difference of one bit conceals a decision problem. Let
$\mathcal B_K$ ask, given a strictly positive rational table $T$
and a nonnegative integer $B$, whether $C_K(T)\le B$.

\begin{theorem}\label{thm:complexity}
The problem $\mathcal B_{\Q}$ and rational solvability of integer
polynomial equations reduce to each other by computable many-one
reductions. In the direction from polynomial equations, the output
always satisfies
\begin{equation}\label{eq:promise}
 C_{\R}(T)=B,\qquad C_{\Q}(T)\in\{B,B+1\}.
\end{equation}
For real probabilities, $\mathcal B_{\R}$ restricted to
$B\le 2\ceil{\log_2|Z|}$ is $\exists\R$-complete, where $Z$ is
the common output alphabet. These results continue to hold if
protocols are restricted to at most four messages.
\end{theorem}

\begin{corollary}\label{cor:undecidable}
The undecidability theorem of OpenAI~\cite{OpenAI} implies that
$\mathcal B_{\Q}$ is undecidable even under~\eqref{eq:promise}.
Using the Diophantine representation theorem of Bhargava and
Burungale~\cite{BB}, one can fix both input sizes, the output size
and $B$ and still obtain a complete problem for the computably
enumerable sets under computable many-one reductions. The reductions
produce only instances satisfying~\eqref{eq:promise}.
\end{corollary}

The fixed parameters in this corollary are existential. In particular
the corollary does not assert undecidability at the specific
dimensions in Theorem~\ref{thm:gap}. The two theorems themselves
do not use either recent undecidability theorem.

\pa{Proof idea}
Start with a nonnegative matrix $P$ of total mass one. A nonnegative
factorization writes $P$ as a mixture of product distributions. The
protocol begins by sampling a mixture index. Bob then announces a
sign. Within either sign the parties use a cell of the matrix or an
auxiliary output. The auxiliary outputs are chosen so that every
possible distribution on the columns needs all of them.

In an arbitrary protocol, stop at the first prefix at which the
sign becomes known. Every such prefix contributes a product
distribution to the cell probabilities and must still allow every
auxiliary output of its sign. Thus each sign needs at least as many
stopping prefixes as the nonnegative rank, and every prefix needs
a long continuation. Prefix-freeness adds these two costs even if
the protocol interleaves the choices.

\pa{Prior work}
We use the description of perfect security by conditional
likelihoods developed in~\cite{BKMN22}. The rational witnesses in
\cite[Remark~1]{BKMN22} concern the round iteration $S^{(r)}$,
which permits multiway choices. The bit iteration $T^{(c)}$ in
their equation~(8) allows only binary splits. A bound on rounds
alone gives no guarantee of preserving a specified bit budget.
Earlier characterizations for restricted randomized tasks
include~\cite{DP}.

For two separate correlated outputs with no private inputs,
Zhang~\cite[Theorem~4.4]{Zhang} gives the communication cost
$\ceil{\log_2 r_{\R}(P)}$ for generating the joint law $P$.
Our reduction forces this rank term inside a private protocol
with two inputs and a single common output. The earlier
undecidability result for finite sampling~\cite{Finite} concerns
whether \emph{some} finite budget works, with arbitrary real
transition probabilities. A different result~\cite{Eventual}
concerns almost-sure termination. Here every instance produced
by the reduction has an explicitly bounded rational protocol.
The issue is whether a prescribed cost can be met. The matrix
example uses the rational and real ranks determined in~\cite{CKMSW}.
The passage from polynomial equations to rank uses Shitov's
universality theorem~\cite{Shitov,ShitovFull}.

\section{The protocol model and its likelihoods}\label{sec:model}

The target $T(i,j,z)$ is the probability of output $z\in Z$
on input pair $(i,j)$. All alphabets are finite. The parties have
independent private random tapes, no setup and unrestricted local
computation. Each follows the protocol. A protocol is a public
binary tree. Each internal node names the sender of the next bit.
The transcript determines when the parties stop. Equivalently,
each message is a maximal run by one sender with a prefix-free
encoding. We charge every transmitted bit, including any signal
needed to determine a message boundary.

The parties must output the same label with the prescribed law.
For either passive corruption there must be a single simulator
that, given the local input and common output, reproduces the
conditional distribution of the entire view including the tape
and transcript. We restrict next-bit probabilities on reachable
local histories. A finite choice with weights in $K$ can be
serialized in $K$ by conditioning along its code tree. Rejection
sampling with fair bits can implement rational transitions with
almost-sure local termination. Unbounded local use of fair bits
can also generate computable irrational probabilities. Our
restriction is on the conditional laws of the transmitted bits.

\subsection{Reference trees}

Let $\star$ be a reference input for each party. Give each output
$z$ a reference probability $p_z>0$, an Alice vector $X_z$ and a
Bob vector $Y_z$. Denote their means by $x_0,y_0$ and suppose
\[
 \sum_z p_z X_zY_z^{\mathsf T}=x_0y_0^{\mathsf T}.
\]
Add one ordinary input for each coordinate of the corresponding
vector. Take nonzero slopes $\rho,\eta$ so that the functions
\begin{align*}
 F_x(\star)&=G_y(\star)=1,\\
 F_x(i)&=1+\rho(x_i-x_{0,i}),&
 G_y(j)&=1+\eta(y_j-y_{0,j})
\end{align*}
are positive on the two convex hulls. The table
\begin{equation}\label{eq:table}
              T(i,j,z)=p_z F_{X_z}(i)G_{Y_z}(j)
\end{equation}
has total probability one on each input pair, by expansion.
Assume all the defining data belong to $K$.

\begin{lemma}\label{lem:tree}
For~\eqref{eq:table}, a budget of $B$ bits suffices over $K$ if
and only if there is a binary tree of depth at most $B$ with
positive branch probabilities in $K$ and terminal label masses $p_z$
such that the following rule holds. Write $x_t,y_t$ for the
conditional means of the label vectors below a reachable prefix
$t$. At every split, one of these two means is the same in both
children. At every reachable prefix,
\begin{equation}\label{eq:moment}
 \mathbb E[XY^{\mathsf T}\mid t]=x_t y_t^{\mathsf T}.
\end{equation}
\end{lemma}
\begin{proof}
First take a private protocol. Delete unreachable edges and
contract deterministic steps. A reachable leaf has a single
label. Indeed, under a full-support product prior, consistency
with a transcript imposes separate conditions on the two local
records, each consisting of an input and a tape. Conditional
independence and agreement force the label to be constant.

For a leaf $t$ with label $z$, the two simulators imply
\[
 \Pr[t\mid i,j]=T(i,j,z)A_t(i)=T(i,j,z)B_t(j).
\]
Strict positivity forces both multipliers to be one constant
depending only on the leaf. Thus any reachable prefix has positive
probability on all input pairs. Take the tree law on $(\star,\star)$
as the reference law. At any such prefix the likelihood relative to
the reference law equals
$\mathbb E[F_X(i)G_Y(j)\mid t]$, by summing over the leaves.
The independence of the tapes factors the likelihood into its
two values with the opposite input at $\star$. These are
$F_{x_t}(i)$ and $G_{y_t}(j)$. Expanding gives~\eqref{eq:moment}.
Only the sender's factor changes at a bit, and the slopes are
nonzero. This proves the rule. Conditional means and reference
masses belong to $K$.

Conversely, if the Bob mean stays fixed, Alice sends the bit.
For a child $t'$ of $t$ with reference probability $p(t'\mid t)$
she uses the conditional probability
\[
            p(t'\mid t)\frac{F_{x_{t'}}(i)}{F_{x_t}(i)}.
\]
If the Alice mean stays fixed Bob uses the corresponding $G$ ratio.
The changing coordinate averages to the parent value, so these
choices are normalized. Multiplying along a path telescopes both
ratios. Every leaf probability is its reference mass times the
two terminal likelihoods. This gives the target law, and a simulator
can sample a leaf given its output using the reference law. It
then samples the local tape conditioned on the local input and
transcript. The two tape constraints factor, so no other input is
needed. Finally,~\eqref{eq:moment} follows also by induction in any
reference tree satisfying the rule, since one factor is fixed at
each split.
\end{proof}

\section{Exact communication cost}\label{sec:formula}

Let $P$ be a nonnegative rational $n\times m$ matrix of mass one.
Write $r_K(P)$ for the least number of nonnegative rank-one
matrices over $K$ summing to $P$. Let $a,b$ be its row and column
marginals. Put
\[
 h(k)=\ceil{\log_2 k},\qquad d=h(n)+h(m),\qquad L=2^d .
\]
We extend distributions on the $m$ columns by zeros to length $L$.
In this space define, for $1\le\ell\le L$,
\[
 w_\ell=(L+1)e_\ell-\one,\qquad
 \lambda_\ell(q)=\frac{q_\ell+1}{L+1},
\]
where $e_\ell$ denotes a coordinate vector and $\one$ is the
all-ones vector. For every probability vector $q$ the
$\lambda_\ell(q)$ are positive, sum to one and are the unique
convex weights representing $q$ as a combination of the
$w_\ell$. Indeed, the $\ell$th coordinate of any such combination
with weights $c$ equals $(L+1)c_\ell-1$.

\subsection{Two signs and the auxiliary outputs}

Write $X=(U,R_+,R_-)$ with $U\in K^n$, and $Y=(S,V)$ with
$V\in K^L$. For each sign $\sigma\in\{+1,-1\}$ let $f_\sigma$
be its coordinate vector in $K^2$. Include the following labels
for each sign.
\[
\begin{array}{lccc}
 \text{Label} & p_z & X_z & Y_z\\ \hline
 \text{Cell }(\sigma,i,j),\ P_{ij}>0
     &P_{ij}/4 &(e_i,f_\sigma)&(\sigma,\sigma e_j)\\[2pt]
 \text{Auxiliary }(\sigma,\ell),\ 1\le\ell\le L
     &\lambda_\ell(b)/4 &(0,-f_\sigma)&(\sigma,\sigma w_\ell)
\end{array}
\]
For each sign, each of the two groups has mass $1/4$.
Thus $x_0=(a/2,0,0)$ and $y_0=0$. The mean of $XY^{\mathsf T}$
is zero. The contribution from $U$ cancels between signs.
For $R_\sigma$ the two groups of sign $\sigma$ have opposite
values and the same conditional mean of $Y$, namely
$(\sigma,\sigma b)$.

Use~\eqref{eq:table} with $\rho=1/4$ and
$\eta=1/(2(L+1))$. All entries of $X$ lie in $[-1,1]$ and
all entries of $Y$ in $[-L,L]$. Thus the resulting table $T_P$
is strictly positive, rational, and has $n+3$ inputs for Alice
and $L+2$ for Bob.

\begin{theorem}\label{thm:formula}
For $K=\R$ or $K=\Q$,
\[
                    C_K(T_P)=2+d+h(r_K(P)).
\]
At most four messages suffice for the upper bound.
\end{theorem}

\subsection{The protocol from a factorization}

\begin{proof}[Proof of the upper bound]
By taking the mass and normalized marginals of each nonzero
summand in a minimum factorization, write
\[
         P=\sum_{s=1}^{r_K(P)}\pi_s u_s q_s^{\mathsf T}
\]
with positive weights summing to one and probability vectors on
the rows and columns. All parameters belong to $K$. We describe
the reference tree. Lemma~\ref{lem:tree} converts it into the
input-dependent protocol.
\begin{enumerate}
\item Alice sends $s$ with probability $\pi_s$. The Alice mean
becomes $(u_s/2,0,0)$.
\item Bob sends a uniform sign $\sigma$. The Bob mean becomes
$(\sigma,\sigma q_s)$.
\item Alice sends a fair flag. For a cell she also samples and
sends a row $i$ with law $u_s$, reaching $(e_i,f_\sigma)$.
For an auxiliary output she reaches $(0,-f_\sigma)$.
\item Bob sends $j$ with law $q_s$ for a cell, or $\ell$ with
law $\lambda(q_s)$ for an auxiliary output.
\end{enumerate}
Each changed mean averages to its parent. In particular both
options in the last step have the same Bob mean before his
message. The factorization gives the cell masses, and nonnegativity
precludes zero cells. Since $\sum_s\pi_s q_s=b$ and $\lambda$
is affine, the auxiliary masses are also correct.
Encoding a multiway choice with a binary tree preserves the fixed
mean at each intermediate prefix. After the index and the two flag
bits the cost is at most $h(n)+h(m)$ on the cell branch and
$\log_2 L$ on the auxiliary branch.
\end{proof}

\subsection{Why further interaction cannot save a bit}

\begin{proof}[Proof of the lower bound]
Use the reference law of an arbitrary protocol and discard
zero-probability edges. A prefix is mixed if both signs occur
with positive probability below it. For either sign $\sigma$ the
terminal identity $R_\sigma S=\sigma R_\sigma$ gives, by
\eqref{eq:moment},
\[
 (\sigma-\mathbb E[S\mid t])\,\mathbb E[R_\sigma\mid t]=0.
\]
At every mixed prefix the conditional means of both $R$
coordinates therefore vanish.

Stop each path at its first prefix with a fixed sign. These
prefixes form a prefix-free partition since the root is mixed
and every leaf has a sign. The last bit of each stopping prefix
was sent by Bob, as only he can change the mean of $S$.
Consequently the two $R$ coordinates still have mean zero.
This argument imposes no restriction on any earlier sender.

Fix such a prefix $t$ of sign $\sigma$ and condition on it.
The cell and auxiliary groups now have equal probability by
the zero mean of $R_\sigma$. By~\eqref{eq:moment},
$\mathbb E[R_\sigma V\mid t]=0$, so the two groups have the same
conditional mean $q_t$ of $\sigma V$. Within the cell group this
is a probability distribution on columns. Within the auxiliary
group its only representation uses the weights
$\lambda_\ell(q_t)>0$ for every $\ell$. There are at least $L$
distinct auxiliary outputs and at least one cell below $t$.
Thus some continuation requires at least $d+1$ further bits.

Let $u_t$ and $M_t$ be the conditional row distribution and
joint row-column distribution within the cell group below $t$.
Since $U=0$ for the auxiliary group, another application
of~\eqref{eq:moment} gives
\[
 \tfrac12 M_t
 =\mathbb E[U(\sigma V)^{\mathsf T}\mid t]
 =\mathbb E[U\mid t]\mathbb E[\sigma V\mid t]^{\mathsf T}
 =\tfrac12 u_t q_t^{\mathsf T},
\]
with zero padding understood. Summing just the cell probabilities
for one sign and multiplying by four gives
\[
 P=\sum_{t\,:\,\mathrm{sign}(t)=\sigma}
       2\Pr_{\star,\star}[t]\,u_t q_t^{\mathsf T}.
\]
This is a nonnegative factorization over $K$ for each sign
separately. We need at least $2r_K(P)$ stopping prefixes in all.
For a budget $B$ every one has length at most $B-d-1$.
Prefix-freeness gives $2r_K(P)\le 2^{B-d-1}$, proving the claim.
\end{proof}

\section{From a rank threshold to a bit budget}

A nonnegative rank-one summand supported on a block diagonal
matrix cannot meet two distinct diagonal blocks. Otherwise the
product of its row and column factors would be positive at an
off-block zero. This proves additivity of nonnegative rank under
direct sums over each of our fields. Dividing a matrix by a
positive scalar in its field preserves the rank.

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Use the rational $6\times11$ matrix $M$ of
Chistikov, Kiefer, Maru\v{s}i\'c, Shirmohammadi and
Worrell~\cite[Theorem~2]{CKMSW}. They show
$r_{\R}(M)=5$ and $r_{\Q}(M)=6$. Take $P$ to be
$M\oplus I_3$ divided by its total mass. The ranks become
eight and nine. Thus $n=9$, $m=14$, $d=4+4=8$ and $L=256$.
Theorem~\ref{thm:formula} gives the stated input counts and
costs $2+8+3=13$ and $2+8+4=14$.
\end{proof}

\begin{lemma}\label{lem:pad}
Given a nonzero nonnegative rational $n_0\times m_0$ matrix $M$
and $1\le k\le \min(n_0,m_0)$, one can construct in polynomial
time a strictly positive rational table $T$ and budget $B$ with
$B\le 2\ceil{\log_2|Z|}$ such that for both fields
\[
 C_K(T)=
 \begin{cases}
 B & \text{if }r_K(M)\le k,\\
 B+1 & \text{otherwise}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Take the least power of two $D\ge\max(2k,n_0,m_0)$.
Normalize $M\oplus I_{D-k}$ to obtain $P$. With the padded
dimensions $n,m$ define $T=T_P$ as before and put
$B=2+d+\log_2D$. Then
\[
       D/2<r_K(P)=r_K(M)+D-k\le 2D.
\]
The inequality $r_K(P)\le D$ is equivalent to $r_K(M)\le k$.
The cost formula proves the two alternatives.

Both padded dimensions exceed $D/2$, so $d\ge\log_2D$.
There are at least $2L$ labels and $L=2^d$, giving the budget
bound. Also $L<4nm$. All entries use rational sums, products
and quotients with polynomial bit lengths. The entire table can
be written explicitly without finding a factorization.
\end{proof}

\section{Decision problems}\label{sec:decision}

\subsection{The test for a given tree}

Fix a public binary tree with leaf labels in $Z$. Assign one
variable to the probability of taking the first child at each
internal node for each input of its sender. Require each
probability to lie in $[0,1]$. Let $W_t(i,j)$ be the product of
the edge probabilities on the path to leaf $t$. For a leaf
labeled $z$ require
\begin{equation}\label{eq:leaf}
 W_t(i,j)=c_t T(i,j,z),\quad c_t\ge0,\qquad
 \sum_{t\text{ labeled }z}c_t=1\quad\text{for every }z.
\end{equation}
For any strictly positive rational target the leaf argument of
Lemma~\ref{lem:tree} proves necessity. It also proves sufficiency,
since the simulator can choose the leaf with probability $c_t$
given $z$ and recover its own tape conditionally. With transition
probabilities in $K$ the multipliers are in $K$, by division at
a fixed input pair. A finite budget gives finitely many such
systems.

\pa{Real probabilities}
If $B\le 2\ceil{\log_2 |Z|}$ the full binary tree has polynomial
size in the explicit input length. Guess the shape inside this tree
by Boolean variables for used nodes, stopping, sender and leaf
label. Impose the root and parent-child consistency rules and,
for the four-message restriction, keep a count of changes of
speaker along each live path. These are polynomial-size Boolean
circuit tests and can be written as polynomial equations on
Boolean variables. For each input pair, variables for prefix
probabilities obey the local multiplication rule at active nodes.
Impose~\eqref{eq:leaf} at the selected leaves, using the label
indicators in the sums. This gives a polynomial-size existential
real formula.

Conversely, the nonnegative rank threshold problem is
$\exists\R$-complete by Shitov~\cite[Theorem~2]{Shitov}.
Lemma~\ref{lem:pad} reduces it to the stated budget range.
Trivial matrices and thresholds outside the indicated range can
be sent to fixed yes or no instances. For example, use a single
input pair, a common fair bit and a budget of one or zero.
The same reduction works with a four-message cap.

\pa{Rational probabilities}
For a prescribed finite budget the disjunction of systems
in~\eqref{eq:leaf} can be converted to a single polynomial
equation over the rationals. A nonnegative rational number
is a sum of four rational squares, by applying Lagrange's
theorem after clearing a square denominator. Thus all weak
inequalities can be replaced by equations with new variables.
Use a sum of squares to impose simultaneous equations and a product
to express a finite disjunction. Clear denominators. This gives
one direction of the computable equivalence without any bound
on the lengths of rational witnesses.

\subsection{A cube with a real point on every instance}

For the converse we want a bounded polynomial system that always
has a real point but retains the original question about rational
points. Let $f(z)=\sum_\alpha f_\alpha z^\alpha$ be an integer
polynomial in $s$ variables. Take an integer $e\ge1$ at least
its degree. For $u\in[0,1]^s$ and $v\in[0,1]$ put
\[
 \delta(v)=2-4v^2,\qquad
 g(u,v)=\sum_\alpha f_\alpha(2u-\one)^\alpha
                            \delta(v)^{e-|\alpha|}.
\]
For any rational $v$ the denominator $\delta(v)$ is nonzero.
Thus a rational zero of $g$ gives a rational zero
$(2u-\one)/\delta(v)$ of $f$. Given a rational zero $z$ of $f$,
choose rational $v$ sufficiently close to $1/\sqrt2$ that
$u=(\one+\delta(v)z)/2$ lies in the cube. This gives the reverse
implication. The real point $u=\one/2$, $v=1/\sqrt2$ is always
a zero, since each summand vanishes there.

Shitov's universality theorem~\cite[Section~2]{Shitov} constructs
a nonnegative rational matrix $M$ and a factorization size $k$
whose factorization space is strongly equivalent to the cube zero
set of $g$. The equivalence is generated by coordinate permutations
and projections with rational inverse maps on the sets. Hence it
preserves the existence of a rational point in both directions.
A rational nonnegative rank-one matrix can be factored into
rational vectors by pivoting on a nonzero entry. A representation
with fewer nonzero summands can be enlarged to the required size
by splitting summands into distinct positive rational multiples.
Consequently $r_{\R}(M)\le k$, and $r_{\Q}(M)\le k$ holds precisely
when $f$ has a rational zero.

Apply Lemma~\ref{lem:pad}. A trivial always-yes rank instance can
instead use a fixed one-cell matrix at threshold one. The real
point excludes an always-no rank instance. This proves
Theorem~\ref{thm:complexity}, including the promise. This part of
the reduction needs computability only. It makes no polynomial-time
claim for expanding a polynomial whose exponents are given in binary.

\subsection{The number of parameters}

\begin{proof}[Proof of Corollary~\ref{cor:undecidable}]
OpenAI~\cite[Section~7]{OpenAI} gives Turing degree $0'$ for
rational polynomial solvability, with the number of variables
unbounded. The reductions of Theorem~\ref{thm:complexity} give
the same degree for $\mathcal B_{\Q}$ and imply undecidability
even on the promise.

For the fixed-size result take a complete computably enumerable
set of natural numbers, viewed as a subset of $\Q$. By Bhargava
and Burungale~\cite[Corollary~1.2(1)]{BB} it has a fixed
Diophantine representation over $\Q$. Substitute the integer code
as the free parameter and clear denominators. The number of
variables and the degree are bounded independently of the code.
The same holds after the cube transformation with a fixed $e$.
We need matrix
dimensions bounded independently of the coefficient heights.
A running-time estimate in the unary input length alone would
not give this.

We recall the relevant size features of Shitov's construction
\cite[Sections~7--8]{ShitovFull}. Split the equation into two
positive-coefficient sums and add one to both sides so each
constant term is positive. Add the same fresh variable in $[0,1]$
to both sides so both sums have a variable term. For each
nonlinear monomial form successive
products of its variables using the blocks of Lemma~34 there,
with fresh intermediate outputs. Use two blocks of Lemma~33
for the sums, with the same variable for their result. Its
interval may have lower endpoint one and upper endpoint larger
than the sum of all the coefficients on both sides.

Each product block has fixed size. The sum blocks use one
position per term with the coefficient as a numerical entry.
Collect equal linear monomials in each sum. Each variable then
occurs at most once per row and per column, including a squared
input, which occupies distinct rows and columns in a product block.
The blocks are placed on a diagonal. The constant submatrices
already force the sum of the individual rank thresholds, and the
shared variables impose the simultaneous equations at that rank.
The variable-elimination construction of Theorem~32 there adds
a number of rows, columns and rank terms determined by the number
of variables and their occurrence counts. Hence the matrix sizes
and threshold are bounded independently of the coefficients.

It remains to fix the number of positive cells, since only those
cells give labels. Choose a common upper bound $N$ for the two
matrix dimensions and $k$, using the fixed yes instance above for
trivial cases. Adjoin $I_{N-k}$ by direct sum. If the result has
$s$ positive cells, then $s\le N^2+N$. Put $J=N^2+N+1$.
Adjoin a single-row block of length $J$ with $J-s$ ones and
$s$ zeros. This block always has rank one. Pad by zero rows and
columns to $(2N+1)\times(2N+J)$. The resulting matrix has exactly
$J$ positive cells, and its rank is at most $N+1$ exactly when
the original rank is at most $k$, over either field.

Now Lemma~\ref{lem:pad} uses the same padding on every instance.
Its cost bound, both input sizes and the label count are constant.
This proves hardness by a single computable reduction respecting
the promise. Membership in the computably enumerable sets follows
by enumerating finite rational protocols and testing~\eqref{eq:leaf}.
\end{proof}

For such a fixed choice there cannot be a computable upper bound,
as a function of input description length, on the necessary
denominator lengths of transition probabilities in successful
rational protocols at that budget. Otherwise one could enumerate
the finitely many trees and the finitely many candidate
probabilities and test~\eqref{eq:leaf} directly.

\clearpage
\appendix
\section{Formal verification}

The \href{https://github.com/guyz/papers/tree/main/2026/mpc/rational-private-sampling}{Lean sources and verification guide}
use Lean~4.36.0 and a pinned version of Mathlib. All names below
are in the namespace \texttt{RankSampling}. The main theorem
\texttt{private\_exact} proves the cost formula over a linearly
ordered field given a mass-one matrix, a minimal nonnegative
factorization size, finite nonempty index sets and an embedding
of the columns into the auxiliary set of the specified size.

\texttt{Binary} describes a binary protocol with one sender
per bit and one label per leaf. \texttt{PrivateBits} requires
the correct joint law of transcript and output with a simulator
for each party. \texttt{private\_iff} connects those conditions
to the likelihood equations in \texttt{Flow} for positive local
factors equal to one on the reference inputs. \texttt{compilation}
and \texttt{channel\_iff} give the connection to the split trees
of Lemma~\ref{lem:tree}. Zero cells have unused names of mass zero
in Lean. Removing them changes no reachable transcript. For a
general strictly positive table with nonempty input sets,
\texttt{private\_multipliers} proves the equivalence between
transcript simulation and~\eqref{eq:leaf}.

For local records with product support at a transcript,
\texttt{common\_label} derives the leaf label from agreement.
For a finite nonempty local record space, \texttt{records\_iff}
checks projection and reconstruction given the factorization
of the joint masses into local consistent weights and the
other party's likelihood. It applies separately to each party.

The theorems \texttt{private\_reduction} and \texttt{private\_one\_bit}
check the padded rank test and the two possible costs under the
dimension and padding hypotheses in Lemma~\ref{lem:pad}.
\texttt{example\_cost} takes the field-dependent ranks in
\cite{CKMSW} as hypotheses. \texttt{Cube.rational\_iff} and
\texttt{Cube.real\_zero} verify the cube transformation given a
list of integer monomials and the indicated degree bound.

The proofs use Mathlib's ordered fields, finite sums and
cardinalities, integer logarithms and irrationality of $\sqrt2$.
The manuscript supplies the passage from arbitrary private tapes
to the factorization of local records, the four-message grouping,
the encoding sizes and decision procedures, the use of Shitov's
theorem including the fixed-size argument, and the number-theory
implications. Neither undecidability theorem is assumed as an axiom
in the Lean development.
\end{document}